\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=31mm,top=30mm,bottom=31mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks,unicode,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Optimal tower heights for Szemer\'edi's regularity lemma},
 pdfauthor={Ruonan Li and Chuandong Xu}}
\hypersetup{bookmarksdepth=2,bookmarksnumbered=true}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}

\newcommand{\cD}{\mathcal D}
\newcommand{\cut}{\square}
\newcommand{\ls}{\log_2^*}
\newcommand{\indep}{R_{\mathrm{ind}}}
\newcommand{\indker}{R_{\mathrm{ind}}^{\mathrm{w}}}
\newcommand{\av}{\operatorname{avg}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\clip}{\mathcal T}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\renewcommand{\thefootnote}{\fnsymbol{footnote}}%
\LARGE\bfseries Optimal tower heights for\\[4pt]
Szemer\'edi's regularity lemma\nobreak\hspace{0.4em}\footnote[2]{\raggedright Both authors were supported by the
National Natural Science Foundation of China (No.~12571378).}\par}
\bigskip
\begin{tabular}{@{}c@{\qquad\qquad}c@{}}
  \large Ruonan Li\textsuperscript{1,2} &
  \large Chuandong Xu\textsuperscript{3}\\[1pt]
  \small\href{mailto:rnli@nwpu.edu.cn}{\texttt{rnli@nwpu.edu.cn}} &
  \small\href{mailto:xuchuandong@xidian.edu.cn}{\texttt{xuchuandong@xidian.edu.cn}}
\end{tabular}\par
\medskip
{\small
\textsuperscript{1}School of Mathematics and Statistics, Northwestern Polytechnical University,\\
Xi'an, Shaanxi 710129, P.R.~China\\[2pt]
\textsuperscript{2}Xi'an-Budapest Joint Research Center for Combinatorics,\\
Northwestern Polytechnical University, Xi'an, Shaanxi 710129, P.R.~China\\[2pt]
\textsuperscript{3}School of Mathematics and Statistics, Xidian University, Xi'an, Shaanxi 710071, P.R.~China\par}
\smallskip
\end{center}

\begin{abstract}
Let $R(\eps)$ be the least $M$ such that every graph on at least
$1/\eps$ vertices admits an equitable partition into $m$ classes,
$1/\eps\le m\le M$, with at most $\eps m^2$ irregular ordered pairs
of distinct classes at tolerance $\eps$. We prove that
\[
 \ls R(\eps)=\Theta\!\left(\frac{\eps^{-9/2}}{\log(1/\eps)}\right).
\]
If the rows and columns of a bipartite adjacency matrix may be
partitioned independently, the optimal height is instead
$\Theta(\eps^{-4})$. The distinction is present even for symmetric
matrices. For independent partitions with relative test sizes $u,v$,
density tolerance $\eps$ and exceptional proportion $b$, the optimal
height is $\Theta(1/(b\eps^2\max\{u,v\}))$ as the parameters tend
to zero with $\max\{u,v,\eps,b\}\cdot\log^2(1/\min\{u,v,\eps,b\})\to0$.
\end{abstract}

\section{Introduction}\label{sec:intro}

A regular partition of a graph uses the same classes on the two axes
of its adjacency matrix. A natural way to try to improve the bound
in the regularity lemma is to keep the rows fixed while refining the
columns, and then to interchange their roles. This makes many energy
increments possible at the cost of a single exponential. It produces
two partitions, however, and their common refinement need not be
regular. We show that requiring one partition changes the order of
the tower height.

\subsection{The two partition problems}

For nonempty sets $A,B$ of vertices write $d(A,B)$ for the proportion
of ordered pairs in $A\times B$ that are edges. We say that $(A,B)$ is
\emph{$\eps$-regular} if
\[
 |d(S,T)-d(A,B)|\le\eps
 \quad\text{whenever}\quad S\subseteq A,\ T\subseteq B,\quad
 |S|\ge\eps|A|,\quad |T|\ge\eps|B|.
\]
A partition is equitable if its classes are nonempty and their sizes
differ by at most one. There is no exceptional class.

\pagebreak[3]
For $0<\eps<1/2$ put $m_0=\lceil 1/\eps\rceil$. Define $R(\eps)$
to be the least $M$ such that every simple graph on $n\ge m_0$
vertices admits an equitable partition into $m$ classes,
$m_0\le m\le\min\{n,M\}$, with at most $\eps m^2$ irregular
\emph{ordered pairs of distinct classes}. Write $\ls x$ for the least
number of iterations of the binary logarithm that bring $x$ down to
at most one. Unsubscripted logarithms are natural.

\begin{theorem}\label{thm:main}
As $\eps\downarrow0$,
\[
 \ls R(\eps)=\Theta\!\left(\frac{\eps^{-9/2}}{\log(1/\eps)}\right).
\]
\end{theorem}

For $0<u,v,\eps,b<1/2$ and independent row and column partitions, allow the
relative sizes of $S$ and $T$ to be at least $u$ and $v$, respectively,
and retain the density tolerance $\eps$. Call such a pair
\emph{$(u,v;\eps)$-regular}. Let $\indep(u,v;\eps,b)$ be the least $M$
such that every bipartite graph with $n$ vertices on each side,
$n\ge\lceil 1/b\rceil$, has an equitable partition on each side into
the same number $m$ of classes, with
\[
  \lceil1/b\rceil\le m\le\min\{M,n\},
\]
and at most $bm^2$ failures of $(u,v;\eps)$-regularity among the
$m^2$ cross pairs. In particular, no pairs of matching indices are
exempt. Put $\rho=\min\{u,v,\eps,b\}$ and $\lambda=\max\{u,v,\eps,b\}$.

\begin{theorem}\label{thm:ind}
As the four parameters tend to zero subject to
$\lambda\log^2(1/\rho)\to0$, we have, with absolute implied constants,
\[
 \ls\indep(u,v;\eps,b)=
 \Theta\!\left(\frac{1}{b\eps^2\max\{u,v\}}\right).
\]
The same estimate holds for measurable $[0,1]$-valued bipartite kernels with
independent partitions and exceptional pairs measured by weight,
as specified in Section~\ref{sec:notation}.
\end{theorem}

This regime includes any four fixed positive powers of a common
small parameter. In particular,
\begin{equation}\label{eq:comparison}
 \ls\indep(\eps,\eps;\eps,\eps)=\Theta(\eps^{-4}).
\end{equation}

Apply just the upper bound in \eqref{eq:comparison} to two copies of
the vertex set of a graph witnessing the lower bound in
Theorem~\ref{thm:main}, putting the original adjacency matrix between
them. The very same matrix admits independent partitions of height
$O(\eps^{-4})$, whereas a common partition needs height
$\Omega(\eps^{-9/2}/\log(1/\eps))$ even if its diagonal blocks are
ignored. Thus the comparison does not rely on allowing a more general
matrix in the second problem.

\subsection{Earlier bounds}

Szemer\'edi's proof \cite{Sz} refines a partition by witnesses to
irregularity. In an irregular pair of weight $w$, the witness
rectangle has weight at least $\eps^2 w$ and its density differs from
the pair density by more than $\eps$. The gain in mean square density
is therefore at least $\eps^4 w$. Summing over irregular pairs gives
the familiar tower height $O(\eps^{-5})$, with constant slack for
equitability. Gowers \cite{Gowers} showed that tower growth of height
polynomial in $1/\eps$ is necessary. See also the shorter proof of
Moshkovitz and Shapira \cite{MS}.

There are two relevant distinctions between quantitative versions of
the lemma. First, the proportion of exceptional pairs can be varied
separately from the test size and the density tolerance. Conlon and
Fox \cite[Theorem 1.1]{CF} obtained a matching tower height of order
$1/b$ for the exceptional proportion $b$ with suitable fixed values of
the other two parameters. Here all parameters tend to zero.

Second, define the irregularity of a pair to be
\[
  \max_{S\subseteq A,\,T\subseteq B}
  \big|e(S,T)-d(A,B)|S||T|\big|,
\]
where $e(S,T)$ counts ordered edges. Fox and Lov\'asz \cite{FL}
determined the height, of order $\eps^{-2}$, for partitions with
\emph{sum} of irregularities at most $\eps n^2$. An $\eps$-regular
pair has irregularity at most $\eps|A||B|$, but the elementary
converse requires a bound of $\eps^3|A||B|$. The distinction matters
when estimating the height. Fox and Lov\'asz discuss the original
formulation separately in their concluding remarks
\cite[p.~30 of the preprint]{FL}. They give the lower bound
$\Omega(\eps^{-2})$ for that formulation and suggest making the
density increments sparse across pairs. We exploit sparsity both
across pairs and within a pair. For the common partition we also
have to control how the mass of a class is distributed across scales.

\subsection{Outline of the proofs}\label{sec:outline}

\paragraph{One-sided approximation.}
Refine the columns until the error made by averaging $W$ on each
column class is small in cut norm, summed over all cells of the
partition. The row variable in this average is unrestricted. A
single refinement of this kind costs one exponential in the number of
row classes, with a parameter-dependent coefficient in the exponent.
For independent partitions we alternate the two sides. When the
column energy changes little, the preceding row refinement still
controls the variation of the column averages within the rows. The
resulting mean square estimate is tested on a proportion $u$ of the
rows, with no loss from restricting the columns. Choosing the side
with the larger test threshold as the rows accounts for $\max\{u,v\}$
in Theorem~\ref{thm:ind}.

\paragraph{A hidden level.}
For a common partition we use the same refinement to build a nested
sequence. At each column level the cut error bound still holds
for every earlier row partition. We choose $L$ consecutive steps on which the
total increase of the one-sided energy is $O(\eps^4)$. A vertex
chooses a level in the block. Its class name reveals the distribution
used to choose the level, together with a fine class drawn from
within the chosen ancestor, but not the level itself.

The difficulty arises when two vertices choose the same level.
It is not enough for this event to be rare: a test may concentrate
on it. We choose a random set of levels whose size is uniform on
$r\asymp\log L$ dyadic scales, and use equal weights on that set.
A Gram matrix estimate gives a factor $(Lr)^{-2}$ in the mean square
of the equal-level contribution, even for tests chosen after the two
class names are known. Balancing this contribution with that from
distinct levels gives $Lr\asymp\eps^{-1/2}$.

\paragraph{Detecting loss of information.}
For the lower bounds, a vertex carries a sequence of labels, each
with exponentially more possible values than the last. A regular
partition must retain enough information to put the true label on a
short list with high probability. To force this, we superimpose
sparse signed increments on the edge densities and clip the result
to $[0,1]$. We study the measure on pairs of points on which a
specified increment is active. Given the classes and the preceding
labels, the two endpoints under this measure are independent.
Their conditional laws give the tests with which to detect the
increment. A second moment estimate prevents the mass of detections
from concentrating on a few irregular pairs.

\paragraph{Why the same block length occurs in the lower bound.}
With independent partitions we transmit information from one side to
the other at each step. With a common partition we can allow the
lists to deteriorate for $L$ steps before restoring their accuracy.
Group the losses within a class according to their masses. A test
applied at the \emph{same} scale on both sides measures the square
of the corresponding loss, because both sides use the same partition.
There are $Lr$ position and scale choices in a block. Sharing the
available pairs equally among them and applying Cauchy--Schwarz to
the $Lr$ losses bounds the total loss by $O(Lr\sqrt{\eps})+o(1)$.
Thus a small constant multiple of $\eps^{-1/2}$ is again the right
choice for $Lr$. Both bounds for a common partition thus involve
order $\eps^{-4}$ blocks, giving the height
in Theorem~\ref{thm:main}.

Section~\ref{sec:upper} proves the upper bounds for kernels.
Section~\ref{sec:bipartite} develops the detection argument and
applies it to independent partitions. Section~\ref{sec:commonlower}
uses it for a common partition. Section~\ref{sec:finite} passes to
equitable partitions of finite graphs.

\subsection{Kernels, tests and weights}\label{sec:notation}

All probability spaces have total mass one. We write $\mu$ on
either space when the coordinate is clear, and $\mu_A$ for the
normalized restriction to a positive-measure set $A$. A kernel
$W:X\times Y\to[0,1]$ is measurable. In the common problem $X=Y$
and $W$ is symmetric. A fractional subset of $A$ is a measurable
function $f:A\to[0,1]$. Its relative size is $\int f\,d\mu_A$.
For two fractional subsets of positive size put
\[
 d_W(f,g)=\frac{\int W(x,y)f(x)g(y)\,d\mu_A(x)d\mu_B(y)}
                  {\int f\,d\mu_A\int g\,d\mu_B}.
\]
We use the same notation for ordinary sets. In a kernel, regularity
always allows fractional subsets. To test lower thresholds $u,v$
it suffices to test sizes exactly $u,v$: scale down the functions
without changing the density.

All partitions are finite and null classes are discarded. A bad
pair $(A,B)$ costs $\mu(A)\mu(B)$. We count \emph{all} ordered pairs,
including diagonal pairs for a common partition. We allow an
independent uniform auxiliary coordinate at each point, ignored by
the kernel. A randomized choice from a finite set given the original
point is thus an ordinary measurable partition on the enlarged
space. Conversely, averaging a test over unused coordinates gives
a fractional test. We can use fresh independent coordinates whenever
needed. This convention also describes a fractional partition of
an atomic probability space. On atomless spaces the upper bounds
below hold without auxiliary coordinates, as explained in
Section~\ref{sec:finite}.

Define $\indker(u,v;\eps,b)$ using these conventions: it is the least
uniform bound on the larger of the two class counts for kernels with
partitions of bad weight at most $b$. There is no size constraint on
the classes. For the common upper bound we ask for one partition
of bad weight at most $\delta$, using $(\delta,\delta;\delta)$
tests. We call this a $\delta$-regular partition in the weighted
setting.

For an integrable $D$ set
\[
 \|D\|_{\cut,A\times B}
  =\sup_{0\le f,g\le1}
     \left|\int_{A\times B}D(x,y)f(x)g(y)\,d\mu(x)d\mu(y)\right|.
\]
This is \emph{not} normalized by the mass of the rectangle.
The cut norm without subscripts $A\times B$ uses the whole
space. Indicators suffice by integration over level sets. We
will explicitly specify a conditional probability space whenever
we use its normalized cut norm.

Write $W_{\cP,\cQ}$ for the kernel of averages over pairs of classes,
and $W_{*,\cQ}$ for the result of averaging only in the second
coordinate. These are orthogonal projections in $L^2$. Their squared
norms are called energies. If $U,U'$ are projections of $W$ onto
nested subspaces in this order, then
\begin{equation}\label{eq:energy}
            \|U'-U\|_2^2=\|U'\|_2^2-\|U\|_2^2.
\end{equation}
All energies are at most one.

Constants in $O(\cdot)$ and $\ll$ are absolute unless a dependence
is indicated. We take all small parameters sufficiently small.
For $E_0(x)=x$, $E_{j+1}(x)=2^{E_j(x)}$, we use the identity
$\ls E_j(x)=j+\ls x$ for $x\ge1$. In particular a bound of the
form $2^{x^C}$ costs at most two additional levels for large $x$.

\section{Upper bounds}\label{sec:upper}

\subsection{Refining one coordinate}\label{sec:refine}

We measure the error of averaging in the column variable by
\[
 {\cal E}(\cP,\cQ)=\sum_{A\in\cP,\,B\in\cQ}
       \|W-W_{*,\cQ}\|_{\cut,A\times B}.
\]
Here $\cP$ determines the rectangles on which the errors are added,
but plays no part in the average we subtract.

\begin{lemma}\label{lem:refine}
Given $\cP,\cQ$ and $\xi>0$, there is a refinement $\cQ'$ of $\cQ$
such that
\[
 {\cal E}(\cP,\cQ')\le\xi,\qquad
 |\cQ'|\le|\cQ|\,2^{|\cP|/\xi^2}.
\]
Any such refinement satisfies
\begin{equation}\label{eq:reverse}
 \|W_{\cP,*}-W_{\cP,\cQ'}\|_2^2
 \le\|W_{\cP,*}-W_{\cP,\cQ'}\|_1\le2\xi .
\end{equation}
\end{lemma}

\begin{proof}
If the sum exceeds $\xi$, choose in each cell one rectangle so that
the absolute integrals of $W-W_{*,\cQ}$ on these rectangles sum to
more than $\xi$. Split each column class by the column sets of its
chosen rectangles, increasing the number of classes by a factor at
most $2^{|\cP|}$. The new column average has the same integral as
$W$ on each chosen rectangle. By disjointness, the change in the
column average has $L^1$ norm greater than $\xi$, hence also $L^2$
norm greater than $\xi$. By \eqref{eq:energy} there are at most
$\xi^{-2}$ such refinements.

For \eqref{eq:reverse}, on each $A\times B$ average $W-W_{*,\cQ'}$
over $A$. Test the original difference on the whole of $A$ against
the positive and negative sets of this average in $B$. Their two
absolute integrals sum to the integral of the absolute value of the
average on the cell. Sum over cells and use that the average takes
values in $[-1,1]$.
\end{proof}

We shall also use the following observation. For a \emph{fixed}
residual $D$, coarsening either partition can only decrease the sum
of its cell cut norms. Indeed, intersect any test rectangle with the
finer cells and apply the triangle inequality.

\subsection{Independent partitions}\label{sec:indupper}

By transposition suppose $u\ge v$. Start with the trivial partitions
$\cP_0,\cQ_0$. At step $j$ apply Lemma~\ref{lem:refine} to refine
$\cQ_j$ to $\cQ_{j+1}$ with rows $\cP_j$ fixed, then apply the
transposed lemma to refine $\cP_j$ to $\cP_{j+1}$ with columns
$\cQ_{j+1}$ fixed. Use $\xi=\rho^6$ throughout. Write
\[
 V_j=W_{*,\cQ_j},\qquad
 \Delta_j=\|V_{j+1}-V_j\|_2^2 .
\]
For $j\ge1$ consider the pair $\cP_j,\cQ_{j+1}$ just before the
next row refinement. The preceding row refinement gives
$\|V_j-W_{\cP_j,\cQ_j}\|_2^2\le2\xi$ by
\eqref{eq:reverse} with the roles exchanged. Thus
\begin{equation}\label{eq:lag}
 \|V_{j+1}-W_{\cP_j,\cQ_{j+1}}\|_2^2
 \le \|V_{j+1}-W_{\cP_j,\cQ_j}\|_2^2
 \le \Delta_j+2\xi .
\end{equation}
The first inequality is best approximation; the two differences
on either side of $V_j$ in the middle expression are orthogonal.

On a cell $A\times B$ the discrepancy of any admissible test from
the cell density is at most
\[
 \frac{\|W-V_{j+1}\|_{\cut,A\times B}}{uv\mu(A)\mu(B)}
 +\left(\frac{\E_{A\times B}
             |V_{j+1}-W_{\cP_j,\cQ_{j+1}}|^2}{u}\right)^{1/2}.
\]
Here and below $\E_{A\times B}$ uses the normalized restrictions.
In the second term the function being tested is constant in the
column variable on $B$. Thus the column test cancels, and
Cauchy--Schwarz on the rows costs only $1/\sqrt u$.

The weight of pairs on which either term exceeds $\eps/2$ is at most
\[
 \frac{2\xi}{uv\eps}+\frac{4(\Delta_j+2\xi)}{u\eps^2}.
\]
Since $\sum_j\Delta_j\le1$, some $1\le j\le\lceil16/(bu\eps^2)\rceil$
makes this bound at most $b$ for small parameters. Starting with a
size bound $x\ge\rho^{-20}$ for both partitions, one application of
Lemma~\ref{lem:refine} replaces it by at most $2^{x^3}$.
Since $\ls(\rho^{-20})=o(1/(bu\eps^2))$ in the stated regime,
this proves the upper bound for $\indker$.

\subsection{Tests at a randomly chosen scale}\label{sec:gram}

In the common partition we shall have to estimate a sum of errors
indexed by the levels at which the two endpoints agree. The tests at
these levels share one mass constraint on each side. We first give
an estimate that takes account of the mass actually used by a test.

For $A,B>0$ and $D\in L^2$ on a product of probability spaces, set
\[
 \Lambda_D(A,B)=
 \sup_{\substack{0\le f,g\le1\\0<\int f\le A,\ 0<\int g\le B}}
 \frac{|\int D(x,y) f(x)g(y)\,d\mu(x)d\mu(y)|}
      {\sqrt{A\int g+B\int f}} .
\]
On dyadic grids $A_j=2^j A_0$, $B_k=2^k B_0$ we have
\begin{equation}\label{eq:gram}
 \sum_{j,k\in\mathbb Z}\Lambda_D(A_j,B_k)^2\ll\|D\|_2^2.
\end{equation}
Indeed, choose one admissible pair of tests at each of finitely many
indices and let $v_{jk}$ be $f\otimes g$ divided by the denominator
above. As $\int ff'\le\min(A_j,A_{j'})$ and
$\int gg'\le\sqrt{\int g\int g'}$, we have
\[
 \langle v_{jk},v_{j'k'}\rangle
 \le\frac{\min(A_j,A_{j'})}{\sqrt{A_jA_{j'}}}
 =2^{-|j-j'|/2}.
\]
The bound $2^{-|k-k'|/2}$ follows by interchanging the variables.
The minimum of the two bounds is summable over the two differences.
Thus the Gram matrix has bounded row sums, whence
$\|\sum c_{jk}v_{jk}\|_2^2\ll\sum c_{jk}^2$ by $2|st|\le s^2+t^2$.
Taking $c_{jk}=\langle D,v_{jk}\rangle$ and pairing the sum with
$D$ gives \eqref{eq:gram} on taking suprema.

For $L$ indices in cyclic order put $r=1+\lfloor\log_2 L\rfloor$.
Choose $j$ uniformly from $0,\dots,r-1$ and a starting index uniformly
and independently. Let $d$ be the uniform probability vector on the
$2^j$ consecutive indices beginning there. For each $i$ and $j$,
\begin{equation}\label{eq:weights}
 \E[d_i\one_{\{d_i=2^{-j}\}}]=1/(Lr).
\end{equation}

\begin{lemma}\label{lem:mixture}
Let $d,e$ be independent vectors with this law. Let $D_i$ be
real-valued square-integrable functions on possibly different product
probability spaces. We have the following bound for $[0,1]$-valued
tests with $\sum_i d_i\int f_i\le\delta$, $\sum_i e_i\int g_i\le\delta$:
\[
 \E_{d,e}\sup_{f_i,g_i}
 \left(\sum_i d_i e_i\left|\int D_i f_i g_i\right|\right)^2
 \ll\frac{\delta^2}{(Lr)^2}\sum_i\|D_i\|_2^2 .
\]
\end{lemma}

\begin{proof}
Omit indices with $d_i e_i=0$. The square in question is at most
\[
  2\delta^2\sum_i d_i e_i
       \Lambda_{D_i}(\delta/d_i,\delta/e_i)^2
\]
by Cauchy--Schwarz: the factor from the squared denominators is
$\sum_i d_i e_i((\delta/d_i)\int g_i+(\delta/e_i)\int f_i)\le2\delta^2$.
This upper bound no longer involves the tests. Take expectations
and apply \eqref{eq:weights} twice, followed by \eqref{eq:gram}.
\end{proof}

\subsection{One partition for both coordinates}\label{sec:commonupper}

Let $W$ be symmetric and $\xi=\delta^6$. Starting with the trivial
partition $\cP_1$, apply Lemma~\ref{lem:refine} with
$\cP=\cQ=\cP_j$ to obtain $\cP_{j+1}$. Write $V_j=W_{*,\cP_j}$
and $W_{ij}=W_{\cP_i,\cP_j}$. Put
\[
 L=\left\lceil\frac{\delta^{-1/2}}{\log(1/\delta)}\right\rceil,
 \qquad r=1+\lfloor\log_2 L\rfloor ,
 \qquad Lr\asymp\delta^{-1/2}.
\]
Among $\lceil C_0\delta^{-4}\rceil$ successive disjoint blocks of
$L$ indices, choose one, $[a,h]$, for which
$\Delta=\|V_{h+1}\|_2^2-\|V_a\|_2^2\le\delta^4/C_0$.
This is possible by telescoping.

We compare all levels in this block to $W_{aa}$. By symmetry,
orthogonality and \eqref{eq:reverse},
\[
 \|V_a-W_{aa}\|_2^2
 =\|W_{\cP_a,*}-W_{aa}\|_2^2
 \le 2\xi+\|W_{a,a+1}-W_{aa}\|_2^2\le2\xi+\Delta,
\]
since the last difference projects $V_{a+1}-V_a$ in the row variable.
The sequence $V_j-W_{aa}$, $a\le j\le h+1$, is a martingale for
the filtration that reveals the entire row and the column class at
level $j$. Its last term $Z$ has squared norm at most $2\xi+2\Delta$.
Consequently
\begin{equation}\label{eq:max}
 U=\max_{a\le j\le h+1}|V_j-W_{aa}|,
 \qquad \int U^2\le8(\xi+\Delta).
\end{equation}
Indeed, splitting at the first crossing of $t$ gives
$t\PP(U\ge t)\le\E[|Z|\one_{\{U\ge t\}}]$. Integrate in $t$ and use
Cauchy--Schwarz.

\paragraph{The class of a point.}
Draw $d$ as in Section~\ref{sec:gram} on the indices $[a,h]$,
then draw $i$ with law $d$. For a point $x$, choose a fine class
$B\in\cP_h$ inside $\cP_i(x)$ proportionally to its mass. Record
only $(d,B)$. These choices are made using the auxiliary coordinate.
Writing $B_i$ for the ancestor of $B$ at level $i$, we have
\[
 \PP(x\in S,\ \text{level }i,\ \text{fine class } B\mid d)
     =d_i\mu(B)\mu_{B_i}(S).
\]
Thus we can sample a class according to its weight by choosing $d$
and $B=\cP_h(y)$ with $y$ an independent point of law $\mu$.
Inside it the point has law $\sum_i d_i\mu_{B_i}$.
Independently sample $(e,C)$ with $C=\cP_h(z)$ for the other class.

Conditioning on the point and its hidden level, any two tests of
relative size $\delta$ give functions $f_i$ on $B_i$ and $g_j$ on
$C_j$ with
$\sum_i d_i\int f_i\,d\mu_{B_i}=\sum_j e_j\int g_j\,d\mu_{C_j}=\delta$.
We bound uniformly the absolute value of
\[
 \sum_{i,j}d_i e_j\int_{B_i\times C_j}
   (W-c) f_i g_j\,d\mu_{B_i}d\mu_{C_j},\qquad c=W_{aa}(y,z).
\]

\paragraph{Four error bounds.}
For $i<j$ replace $W$ by $V_j$, for $i>j$ by the transpose of $V_i$,
and for $i=j$ by $V_{i+1}=V_i+D_i$, where $D_i=V_{i+1}-V_i$.
The first error bound is the corresponding sum, with weights $d_i e_j$,
of the conditional cut norms of the residuals. Its expectation is at
most $\xi$. Indeed, averaging over $y,z$ restores the unnormalized
sum on the ancestor cells. For $i<j$ apply Lemma~\ref{lem:refine} at
step $j-1$, coarsening the rows to $\cP_i$; for $i=j$ use step $i$,
coarsening the columns to $\cP_i$. The remaining case follows by
symmetry.

For $i\le j$ we may replace the second argument of $V_j$ by $z$.
The terms from $V_j-c$ are therefore bounded in absolute sum by
\[
 \delta\sum_i d_i\int f_i(x) U(x,z)\,d\mu_{B_i}(x)
 \le \delta^{3/2}\left(\sum_i d_i\int U(x,z)^2\,d\mu_{B_i}(x)\right)^{1/2}.
\]
The second moment of this last bound is $O(\delta^3(\xi+\Delta))$
by \eqref{eq:max}. The third bound, from $i>j$, has the same
estimate with the roles reversed.

Finally, fixing $y,z$, apply Lemma~\ref{lem:mixture} to the $D_i$
on the normalized spaces $B_i\times C_i$. Averaging over $y,z$
restores the original squared norms, which sum to $\Delta$.
Thus the fourth bound, for the corrections at equal levels, has
second moment $O(\delta^2\Delta/(Lr)^2)$.

By Markov's inequality the probability over $d,e,y,z$ that any
bound exceeds $\delta^3/8$ is
\[
 \ll\frac{\xi}{\delta^3}+\frac{\xi+\Delta}{\delta^3}
        +\frac{\Delta}{\delta^4(Lr)^2}
 \ll\delta^3+\delta/C_0 .
\]
Outside this event, division by $\delta^2$ shows that all test
densities, including that of the whole pair by rescaling, are within
$\delta/2$ of $c$. The bounds involving $U$ may depend on more
than the two recorded classes. But if a class pair is bad, almost
every choice of $y,z$ giving those records must lie in the event.
Thus the bad weight is at most the displayed probability, which is
at most $\delta$ for sufficiently large $C_0$ and small $\delta$.
We obtain a common $\delta$-regular partition with at most
$Lr|\cP_h|$ classes. As in Section~\ref{sec:indupper}, its height
is $O(L\delta^{-4})$, as required.

\section{Detecting a lost label: the independent lower bound}\label{sec:bipartite}

Our lower bounds use two ways to pass from one label to the next.
A \emph{reset} starts with a label which the column classes predict
fairly well and forces the row classes to predict the next label
with small error. This suffices for independent partitions. For a
common partition we shall also use \emph{ordinary steps}, which are
less expensive but allow errors to accumulate. We prove a single
estimate for both steps.

\subsection{Initial information and lists}\label{sec:lists}

For independent partitions let $a=\max(u,v)$; for a common partition
let $a=b=\eps=\delta$. We need only test fractional subsets of
relative size at least $a$ on both sides. Call a class pair bad if it fails this
weaker test at density tolerance $\eps$. Suppose the bad weight is
at most $b$, including diagonal pairs in the common case. We allow
all the auxiliary randomness of Section~\ref{sec:notation}.

Use the parameters
\[
 \theta=\min(a,b,\eps),\qquad \tau=10^4a,\qquad
 \iota=10^{-4},\qquad c=10^{-3},\qquad \gamma=20\eps .
\]
Each space has a \emph{body} of mass $m_*=2/3$. Under the normalized
body law $\mu_*$, a point has a uniform site $z\in[s]$ and independent
uniform labels $X_i\in[n_i]$, where
\[
 s=\lceil\theta^{-100}\rceil,\quad n_0=\lceil\theta^{-1000}\rceil,
 \qquad n_i=\lfloor\exp(\theta^{300}n_{i-1})\rfloor
 \quad(1\le i\le H).
\]
Here $[n]=\{1,\ldots,n\}$. The site, the labels and the fair signs
introduced below are mutually independent. For independent partitions
the first space carries only the even labels and the second only the
odd ones. For a common partition there is just one space, carrying
all the labels. The number $H$ of steps will be chosen separately
for each construction. We use $\E_*$ for expectation under $\mu_*$
or under independent body laws at the two endpoints.

Encode the site and, if present, $X_0$ by a binary word of length
$\ell=O(\log(s n_0))$, with any two words at Hamming distance at
least $\ell/4$. Independent random words work by the binomial tail
bound and a union bound. Divide the complement of the opposite body
into $\ell$ equal parts $D_j$. Between a body point and $D_j$ put
the $j$th bit of its word. Put zero when neither point lies in a
body. We specify the kernel between the bodies below.

In a class $A$ predict the most frequent word of its body points,
breaking ties arbitrarily. Use any word if there are none. Write
$p_w$ for the mass of word $w$ relative to $A$, and
$m=\sum_w p_w$, $p_*=\max_w p_w$. If $d_t(j)$ is the sum for words
with bit $t$ in position $j$, the distance condition gives
\[
 m(m-p_*)\le m^2-\sum_w p_w^2
 \le\frac8\ell\sum_j d_0(j)d_1(j)
 \le\frac{8m}\ell\sum_j\min(d_0(j),d_1(j)).
\]
If both bit masses are at least $a$, every opposite class $B$ with
$\mu_B(D_j)\ge a$ is a bad neighbour of $A$: the two densities on
the same column test are zero and one. These neighbours contain
at least $1/(3\ell)-a\ge1/(6\ell)$ of $D_j$ in absolute mass,
since $a\ell=o(1)$. The $D_j$ are disjoint. Thus the fraction of
such positions is at most six times the mass of bad neighbours.
Dividing by $m$ when positive and averaging, we obtain a prediction
error at most $8(a+6b)/m_*=o(1)$ in the body.

Let $z(A)$ be the predicted site and let $A^\circ$ be the slice of
$A$ in that site, set to $\varnothing$ if $\mu_A(A^\circ)<\iota$.
Call $A$ valid if $A^\circ$ is nonempty. List
\[
 J_i(A)=\{l:\mu_A(A^\circ\cap\{X_i=l\})\ge\tau\}.
\]
An endpoint is covered at level $i$ if it lies in the slice and
its label is listed. Write $e_i$ for the uncovered body fraction
on the side carrying $X_i$. The fraction outside the slices on
either side is at most $o(1)+\iota/m_*$. Hence
\begin{equation}\label{eq:ends}
 e_0\le o(1)+(\iota+\tau)/m_*<0.01,\qquad
 \#\{\text{classes on the last side}\}\ge (1-e_H)\tau n_H .
\end{equation}
Indeed, a correctly predicted initial label can be lost in a valid
class only if its mass there is below the list threshold. At the
last level the union of the lists must contain at least
$(1-e_H)n_H$ labels and each list has length at most $1/\tau$.
The list threshold is relative to the \emph{whole} class. We never
assume regularity of a pair of slices.

\subsection{Assigning the signals to site pairs}\label{sec:sites}

The role of the sites is to separate two issues. We will reuse a
set of site pairs for many levels, keeping the variance of the
sum small there. Within one block, however, different steps will
use disjoint sets of site pairs. A pair of classes can then be
charged for at most one of these steps, since each class predicts
a unique site.

We use the bounded differences inequality: if changing independent
input $j$ changes $F$ by at most $c_j$, then
\begin{equation}\label{eq:bd}
 \PP(|F-\E F|>t)\le 2\exp(-2t^2/\textstyle\sum_j c_j^2).
\end{equation}
Indeed, expose the inputs in order. Conditional on the past, the
next difference of conditional expectations has mean zero and lies
in an interval of length at most $c_j$. Its log moment generating
function has second derivative at most $c_j^2/4$, since this is a
variance under exponential tilting. Integrating twice, iterating the
conditional bounds and optimizing gives \eqref{eq:bd}.

A \emph{region} is a set of site pairs assigned to a collection $I$
of levels. It has a designated row side, column side and density
parameter $\alpha$. Write $U$ for its indicator, with the row site
first. We require
\begin{equation}\label{eq:sites}
 \|U-\alpha\|_{\cut}\le\xi,\qquad \xi=\theta^{20},
\end{equation}
on the uniform site spaces. Regions are disjoint as sets of physical
pairs. In the symmetric construction we reserve also the transpose
of each region and define the kernel there by symmetry.

For polynomially many regions in $1/\theta$ this is possible provided
the $\alpha$'s sum to at most one, counting each twice in the
symmetric construction. Assign each pair independently with the
prescribed probabilities, allowing it to be unused. In the symmetric
case use distinct unordered pairs, choosing each of the two orientations
with probability $\alpha$ for the specified region. This omits the
diagonal, at a cost of at most $1/s$. The effect of one choice on a
normalized rectangle sum is at most $2/s^2$, so \eqref{eq:bd} gives
failure probability at most $2\exp(-\xi^2s^2/8)$ per rectangle.
This suffices even after summing over $4^s$ rectangles per region.

Within one region the sets of label coordinates used at different
levels must be disjoint. At level $i$ write $\alpha_x=(h,l)$ for
the row type and $\beta_y=(k,m)$ for the column type, with old
labels $h,k$ and new labels $l,m$. The following two choices specify
the coordinates and three probabilities.
\begin{itemize}
\item At an ordinary step use $(X_{i-1},X_i)$ at each endpoint.
For a scale $\tau\le q\le1$ take $p=p'=\tau/q$.
\item At a reset use only $l=X_i(x)$ and $k=X_{i-1}(y)$, taking
$h,m$ constant. Set $q=1$, $p=\tau/c$ and $p'=1$.
\end{itemize}
For each level in the region let
\begin{equation}\label{eq:tables}
 T_i(x,y)=D_{hk}P_{\alpha_x,k}Q_{\beta_y,h},
 \qquad w=q^2pp'.
\end{equation}
The three tables have independent Bernoulli entries of means
$q^2,p,p'$, respectively. We shall fix them once and for all.
In particular $w=\tau^2$ at an ordinary step and $w=\tau/c$ at
a reset, where only $P_{l,k}$ is needed. All levels of one region
use the same parameters.

At each column point $y$ take independent fair signs $\sigma_{i,z}(y)$,
one for each level of the region and each possible row site $z$.
Use separate signs for different regions. On this region put
\begin{equation}\label{eq:signal}
 W(x,y)=\clip\left(\gamma\sum_{i\in I}\sigma_{i,z(x)}(y)T_i(x,y)\right),
 \qquad \clip(t)=\min(1,\max(0,1/2+t)).
\end{equation}
Set $W=1/2$ on unused body pairs. We will arrange that in each region
\begin{equation}\label{eq:variance}
 |I|\le\theta^{-5},\qquad \gamma^2 |I| w\le10^{-6}.
\end{equation}
The second condition will keep clipping rare even under the measure
used to detect an individual signal.

\subsection{Fixing the tables before seeing the partition}\label{sec:tables}

The partition can depend on the tables. We will sample a row and
a column and then resample within their respective classes to see
how often the signal remains active. The two row types need not be
independent, nor need the two column types. We therefore fix tables
that work uniformly over these couplings.

\begin{lemma}[Two copies]\label{lem:copies}
The tables at each level can be fixed with the following property.
Take any subprobability measure on a pair of row types, with each
marginal dominated by the uniform row type law, and independently
any such measure on a pair of column types. Form any product of a
subset of the six entries in \eqref{eq:tables} for the two copies.
Its integral differs by at most $\nu=\theta^{80}$ from the integral
of its random-table expectation, counting repeated entries only once.
In particular the assertion holds for one copy.
\end{lemma}

\begin{proof}
A measure of the stated kind on two copies of a $K$-element set
is a convex combination of partial permutation matrices divided
by $K$. To see this, multiply by $K$ and consider the bipartite
graph of strictly fractional entries. Perturb with alternating
signs around a cycle or, in a forest, on a path between two leaves.
The leaves have slack in their sum constraints. Taking the extreme
perturbations in both directions reduces the number of fractional
entries, proving the assertion by induction. By bilinearity there
are thus at most $(K+1)^K$ choices to check on either side of size
$K$.

Put $n=n_{i-1}$ and $N=n_i$. At an ordinary step fix $D$ temporarily.
Changing one entry of $P$ or $Q$ affects a test integral by at most
$2/(n^2 N)$: it specifies one type and the opposite old label in
one of two copies. By \eqref{eq:bd} the probability of an error
greater than $\nu/2$ from the conditional mean is at most
$2\exp(-c_2\nu^2 n^2N)$, for an absolute $c_2>0$. This beats the
$64(nN+1)^{2nN}$ possible tests since
$\log(nN+1)=o(\nu^2 n)$ uniformly for $n\ge n_0$.

To estimate the conditional mean, split each measure into three
parts according as its two types agree, only their old labels agree,
or the old labels differ. Project each part to old labels. On each
of the nine products, coincidences of $P$ and $Q$ entries are now
determined, so their expected product is constant. The remaining
test involves only $D$ on the projected measures, whose marginals
are dominated by the uniform law on $[n]$. Apply the preceding
argument to $D$ with effects $2/n^2$ and tolerance $\nu/18$.
The failure probability is at most
$8(n+1)^{2n}\exp(-c_3\nu^2 n^2)=o(1)$ for an absolute $c_3>0$.
Thus we can choose $D$ first, then $P,Q$.

At a reset apply \eqref{eq:bd} directly to $P$ with effects $2/(Nn)$.
The factor $(N+1)^N(n+1)^n$ is absorbed by the exponential decay
in $\nu^2 Nn$. Each level can be treated separately.
\end{proof}

\subsection{A measure on active pairs}\label{sec:detector}

Fix one region and one of its levels. Suppress the subscript $i$
on $T$. The endpoints $x,y$ belong to classes $A,B$, respectively.
Let $B_*$ be the sum of $\mu(A)\mu(B)/m_*^2$ over bad ordered pairs
of valid classes with $U(z(A),z(B))=1$. This quantity depends on the
region, not on the level.

We use two functions $X(x),Y(y)$ with values in $[0,1]$, supported
on the slices of valid classes. We call them selectors; they may
depend on the partition and on all coordinates of their respective
points. The following conditions specify how much mass they can
select at each label.
\begin{enumerate}
\item\label{cond:mass}
In each row class $A$, each old group has selected mass
$m_{Ah}=\E_A X\one_{\{X_{\rm old}=h\}}$ either zero or in
$[\tau/p,2q]$, and each type has selected mass at most $qp$.
Here $X_{\rm old}$ denotes the row old label, constant at a reset.
Impose the analogous conditions in $B$ with $Y,k,p'$.
All these masses are relative to the whole class.
\item\label{cond:reference}
At almost every row point $x$ with $X(x)>0$ require
\[
 \mu_{A^\circ}\{\tilde x:\alpha_{\tilde x}=\alpha_x\}
 +p\,\mu_{A^\circ}\{\tilde x:\tilde x\text{ has old label }h\}
 \le 1/50.
\]
These are actual fractions in the slice, with no selector.
\end{enumerate}

\begin{lemma}[Detection]\label{lem:detect}
Under these conditions, with $G=\E_* UXY$, we have
\begin{equation}\label{eq:detect}
 B_*\ge 10^{-2}G-\xi
 \ge 10^{-2}\alpha\,(\E_* X)(\E_* Y)-2\xi .
\end{equation}
\end{lemma}

\begin{proof}
The second inequality follows from \eqref{eq:sites} by averaging
the selectors at each site. For the first, use the measure
\[
 d\pi=UXYT\,d\mu_*(x)d\mu_*(y),\qquad M=\int d\pi .
\]
Here $U$ abbreviates $U(z(x),z(y))$. Lemma~\ref{lem:copies} gives
$|M-wG|\le\nu$. The point of $\pi$ is that the current signal is
active on its support, yet \emph{given $A,B,h,k$, the endpoints are
independent}. Indeed $U$ and $D_{hk}$ are then fixed wherever the
selectors are positive. The conditional laws are obtained by
normalizing the following two tests in their whole classes:
\begin{equation}\label{eq:conditional}
 X\one_{\{\text{old label }h\}}P_{\alpha_x,k},
 \qquad Y\one_{\{\text{old label }k\}}Q_{\beta_y,h}.
\end{equation}
Write $R,S$ for their relative masses. The row test in particular
uses $A,h,k$ but does not use $B$ or $Y$.

The lower bound on a selected group in condition~\ref{cond:mass}
makes the tests unlikely to be too small. The upper bounds there
prevent a few class pairs from carrying most of $\pi$.
Condition~\ref{cond:reference} ensures that the signal, always
active on the row test, is usually absent on a fresh row from
the slice.

We give three estimates under this measure. In each use of
Lemma~\ref{lem:copies} fix a pair of sites, then average the
estimates with weights $s^{-2}$. The selectors give submeasures of
the original site laws. For two copies we can repeat a point or
resample in its class with density at most one relative to the
class law, supported on the slice. We can even resample from the
normalized slice: the first draw in a class accounts for at most
the mass of that slice. Thus the second marginal too is dominated
by the site law. More explicitly, at site $z$ the contribution of
class $A$ to the first marginal is at most $s\mu(A^\circ)/m_*$ if
$z(A)=z$, and zero otherwise. Multiplying this bound by
$\mu_{A^\circ}$ and summing gives at most the law conditioned on site $z$.
Projecting to types gives the hypotheses of the lemma. The row and
column measures are formed separately, before inserting the table
entries being estimated.

\paragraph{Small tests.}
We have
\begin{equation}\label{eq:small}
 \int R^{-1}\,d\pi,\quad\int S^{-1}\,d\pi
 \ \le\ (wG+\nu)/\tau .
\end{equation}
Indeed, integrating over each row group cancels $R$, leaving
$\one_{\{R>0\}}\le p m_{Ah}/\tau$ by condition~\ref{cond:mass}.
Thus the first integral is at most
$(p/\tau)\E_* UXY D_{hk} Q_{\beta_y,h}$. Apply the one-copy
estimate with mean $q^2p'$ and use $p\le1$. The second bound follows
by exchanging the two sides.

\paragraph{Comparison with the slice.}
Let $\bar T_A(y)$ be the average of $T(\cdot,y)$ over $A^\circ$.
Then
\begin{equation}\label{eq:reference}
 \int\bar T_A(y)\,d\pi\le 0.03wG+\nu .
\end{equation}
Resample the row in its slice, keeping the column fixed. In the
random-table expectation, conditional on the first signal being
active, the second is active with probability $w$ for a different
old label, $p$ for the same old label but a different type, and one
for the same type. Use condition~\ref{cond:reference} and $w=o(1)$.

\paragraph{Concentration on class pairs.}
Put $J_{AB}=\E_{A\times B}XYT$, extending the integrand by zero
off the slices. We claim that
\begin{equation}\label{eq:charge}
 \int J_{AB}\,d\pi\le10w^2G+\nu,\qquad
 \pi(\mathrm{bad})\le\sqrt{B_*(10w^2G+\nu)}.
\end{equation}
For the first bound resample independently in both classes with
subdensities $X,Y$. If the two ordered pairs of old labels differ,
the expected product of the two signals is $w^2$. Otherwise it is
\[
 w^2 q^{-2}
 p^{-\one_{\{\alpha_x=\alpha_{\tilde x}\}}}
 (p')^{-\one_{\{\beta_y=\beta_{\tilde y}\}}}.
\]
For fixed $x$, integrating the row factor involving $p$ over the
second points with old label $h$ gives at most $2q+qp/p=3q$
by condition~\ref{cond:mass}. The same bound holds for the column
factor. This gives the coefficient $1+9$ by Lemma~\ref{lem:copies}.
For the second inequality, the $\pi$-mass of a class pair in the
region is $\mu(A)\mu(B)J_{AB}/m_*^2$. Apply Cauchy--Schwarz over
the bad pairs.

\paragraph{What regularity allows.}
Say that a detection occurs at $(x,y)$ if the average of
$W(\cdot,y)$ under the normalized row test in \eqref{eq:conditional}
differs from its average on $A^\circ$ by more than $4\eps$.
On a good class pair with $R\ge a$ both row tests are admissible,
since $\iota\ge a$. For either row test, each tail beyond distance
$\eps$ from the full class-pair density has relative mass less
than $a$ in $B$: otherwise that tail is a witnessing column set.
The detecting columns thus have relative mass at most $4a$.
Conditionally on $A,B,h,k$ the detection probability on a good
pair is at most $a/R+4a/S$, which also covers $R<a$. Hence
\begin{equation}\label{eq:allow}
 \pi(\mathrm{detection})
 \le\pi(\mathrm{bad})+5a(wG+\nu)/\tau
\end{equation}
by \eqref{eq:small}.

\paragraph{Interference from other levels.}
Let $Z$ be the argument of $\clip$ in \eqref{eq:signal} with
the current summand omitted. We have
\begin{equation}\label{eq:noise}
 \int Z^2\,d\pi\le 10^{-6}M+\theta^{30}.
\end{equation}
For a square term with index $j\ne i$, condition on the sites and
the two current types. The current $T$ is then fixed and the labels
for $j$ still have their uniform laws. Averaging $X,Y$ separately
over the remaining coordinates gives bounded tests. The one-copy
estimate for $T_j^2=T_j$ therefore gives an integral at most
$wM+\nu$ before multiplication by $\gamma^2$.

For a cross term $j\ne k'$ from the remaining levels, fix all
nonsign coordinates of the column point. Integrate first over the
row, leaving out $Y$. The result before multiplication by $\gamma^2$
is a sum of $\sigma_{j,z}\sigma_{k',z}$ over $z$, with coefficients
of absolute value at most $1/s$, the mass of a row site. The products
are orthogonal as $z$ varies. Thus even after multiplication by
$Y$, the absolute integral is at most $1/\sqrt s$. Summing and
using \eqref{eq:variance} proves \eqref{eq:noise}, since
$\gamma^2(|I|\nu+|I|^2/\sqrt s)\le\theta^{30}$.

\paragraph{Averaging the signs before selection.}
Fix the partition as a function of the points. Let $\mathcal F$ be
the information given by all column coordinates except the current
signs $\sigma_{i,z}$, $z\in[s]$. In varying these signs we do
\emph{not} fix the column class $B$. Write
\[
 F_z(y)=\int_{z(x)=z} UXT\,\one_{\{\mathrm{detection}\}}\,d\mu_*(x).
\]
This is defined without the column class, even where $Y=0$:
on the support of $UXT$ the row test has positive mass almost
surely. Both averages defining detection use rows from site $z$.
Consequently $0\le F_z\le1/s$ and $F_z$ reads only $\sigma_{i,z}$
among the current signs. Thus $F=\sum_z F_z$ is a sum of
conditionally independent terms. Since $\pi(\mathrm{detection})=\E_* YF$,
we may average $F$ over the signs first, even though $Y$ may read
every sign. The error is at most
\[
 \left|\E_*\big[Y(F-\E_*[F\mid\mathcal F])\big]\right|
 \le\big(\E_* \Var(F\mid\mathcal F)\big)^{1/2}\le s^{-1/2}.
\]

On the row test $T=1$. Changing the current sign from minus to
plus increases its average of $W(\cdot,y)$ by at least
\[
 2\gamma\big(1-16\,\av_{\rm row\ test} Z^2\big).
\]
Indeed $\clip$ is nondecreasing and the change is $2\gamma$
where $|Z|\le1/4$, for small $\eps$. The average on the slice
changes by at most $2\gamma\bar T_A(y)$. If
$16\,\av_{\rm row\ test} Z^2+\bar T_A(y)<1/2$, the difference
of the two averages changes by more than $\gamma>8\eps$, so at
least one sign gives a detection. In all cases the probability
before column selection is at least
\[
 1/2-16\,\av_{\rm row\ test} Z^2-\bar T_A(y).
\]
The right side is independent of the current column signs. We
can now multiply by $Y$ and integrate. The normalized row test
is exactly the conditional row law under $\pi$ given $A,h,y$.
By \eqref{eq:reference} and \eqref{eq:noise},
\[
 \pi(\mathrm{detection})\ge
 M/2-16(10^{-6}M+\theta^{30})-0.03wG-\nu-1/\sqrt s .
\]
Combining this with \eqref{eq:charge} and \eqref{eq:allow}, using
$|M-wG|\le\nu$, $w\ge\theta^2$, $B_*\le m_*^{-2}$ and
$a/\tau=10^{-4}$, gives
\[
 0.4G\le\sqrt{10 B_* G}+O(\theta^{28}).
\]
Since $\sqrt{10 B_* G}\le0.2G+12.5 B_*$ and $\xi=\theta^{20}$,
this implies \eqref{eq:detect}.
\end{proof}

\subsection{Resets and independent partitions}\label{sec:reset}

Put $A_0=10^6$. At any reset in a region of density parameter
$\alpha\ge A_0 b$ we claim that
\begin{equation}\label{eq:reset}
 e_{i-1}\le0.1\quad\Longrightarrow\quad e_i<0.01.
\end{equation}
Let $Y$ select all covered old column labels. In each valid row
class let $X$ select the points in its slice with unlisted new label,
except that we select nothing if their mass relative to the class
is less than $c$. The row has only one old group, of selected mass
either zero or at least $c=\tau/p$; each selected type has mass below
$\tau\le p$. The listed column groups have mass at least $\tau$,
and the column type bound is one. The reference condition holds
since $\tau/\iota+\tau/c=o(1)$.

If \eqref{eq:reset} fails then $\E_*Y\ge0.9$ and
$\E_*X\ge0.01-o(1)-(\iota+c)/m_*>0.008$. Lemma~\ref{lem:detect}
contradicts $m_*^2 B_*\le b$. This proves the claim.

For independent partitions use only resets. Take
\[
 H=\left\lfloor\frac{c_1}{b\eps^2 a}\right\rfloor,\qquad
 M_0=2\left\lfloor\frac1{2A_0 b}\right\rfloor
\]
with $c_1>0$ a sufficiently small absolute constant. Assign levels
by residue modulo $M_0$ to $M_0$ regions of density parameter
$1/M_0$ each. In each region the side carrying $X_i$ is the row
side. This orientation is consistent because $M_0$ is even, and
the label coordinates within each region are disjoint.
Now $|I|\le H/M_0+1\le\theta^{-5}$ and
\[
 \gamma^2|I|w\le 400(10^4/c)(2A_0 c_1+\eps^2 a),
\]
so \eqref{eq:variance} holds. Starting from \eqref{eq:ends} and
iterating \eqref{eq:reset} gives $e_H<0.01$.

In either construction this last inequality forces more than
$n_H^{2/3}$ classes by \eqref{eq:ends}. For $x\ge n_0$ the growth
map $F(x)=\lfloor\exp(\theta^{300}x)\rfloor$ satisfies
$F(x)\ge x^2$ and $F(F(x))\ge2^x$ for small $\theta$.
Thus $\ls(n_H^{2/3})\ge\lfloor(H-1)/2\rfloor$. This proves the
independent kernel lower bound in Theorem~\ref{thm:ind}.

\section{The lower bound for a common partition}\label{sec:commonlower}

We now use symmetry to insert many ordinary levels between successive
resets. The key is to measure the loss at a fixed level and scale by
the \emph{same} selector at the two endpoints. Lemma~\ref{lem:detect}
then gives a bound on its squared mass. This allows us to add the
losses over a block using only one region per level and scale, rather
than one for every pair of scales.

\subsection{The construction}

Set $a=b=\eps=\theta=\delta$, so that $\tau=10^4\delta$. Put
\[
 C=100/\iota,\qquad
 \cD=\{\tau\}\cup\{C\tau\,2^j:j\ge0,\ j\in\mathbb Z,\ C\tau\,2^j\le1\},
 \qquad r=|\cD|.
\]
The scales above $\tau$ will measure the masses of groups lost at
a step. The scale $\tau$ will instead measure how many small groups
there are. Take
\[
 L=\left\lfloor\frac{c_0}{r\sqrt\delta}\right\rfloor,\qquad
 V=\lfloor c_1\delta^{-4}\rfloor,\qquad H=(L+1)V ,
\]
for sufficiently small positive absolute constants $c_0,c_1$.
Divide the $H$ levels into $V$ blocks, each with $L$ ordinary steps
followed by a reset.

For every ordinary position in a block and every $q\in\cD$ take
a region of density parameter
\[
                         \alpha=\frac{1}{16Lr}.
\]
Use this region in every block at that position with scale $q$.
For the resets take $R_0=\lfloor 1/(16A_0\delta)\rfloor$ regions
of density parameter $A_0\delta$ each, assigning blocks by residue
modulo $R_0$. The sum of the density parameters, including the
transposes, is at most $1/4$. Choose disjoint regions as in
Section~\ref{sec:sites}. For each region use \eqref{eq:tables}
and \eqref{eq:signal}, and transpose the resulting values on its
reverse. A given level has signals at several scales, but on any
particular site pair there is at most one of them.

The label sets within each region are disjoint since occurrences
are at least $L+1$ levels apart. There are at most $\delta^{-5}$
occurrences per region. For an ordinary region,
$\gamma^2|I|w\le400(10^4)^2c_1$, and for a reset region, using
$|I|\le V/R_0+1$,
\[
 \gamma^2 |I|w\le 400(10^4/c)(32 A_0 c_1+\delta^3).
\]
Choosing $c_1$ sufficiently small gives \eqref{eq:variance}.

\subsection{How much can be lost in one block?}

Suppose a common partition has bad weight at most $\delta$. In a
valid class $A$, fix an ordinary level $i$ and an old listed label
$h\in J_{i-1}(A)$. Let
\[
 \begin{aligned}
 t_h&=\mu_A\{x\in A^\circ:X_{i-1}(x)=h\},\\
 l_h&=\mu_A\{x\in A^\circ:X_{i-1}(x)=h,\ X_i(x)\notin J_i(A)\}.
 \end{aligned}
\]
Thus $t_h\ge\tau$, and $l_h$ is the loss on this group, ignoring
any gains elsewhere. Define a selector $X_{iq}$ on these groups as
follows, setting it to zero elsewhere.
\begin{itemize}
\item For $q\ge C\tau$, if $q\le l_h<2q$, select exactly the points
counted by $l_h$.
\item For $q=\tau$, if $t_h\le1/C$, give every point in the group
weight $\tau/t_h$, regardless of whether it has been lost.
\end{itemize}
In both cases use $X=Y=X_{iq}$. We check the two hypotheses of
Lemma~\ref{lem:detect}. At the larger scales the nonzero selected
masses are in $[q,2q)$, with $q=\tau/p$. Each selected type has
mass below $\tau=qp$ because its new label is unlisted. The
reference bound is at most $\tau/\iota+1/C$, since $p\le1/C$.
At the least scale each selected group has mass exactly $\tau$,
$p=1$, and the reference bound is at most $2/(C\iota)=1/50$.
Here it is the small size of the \emph{whole} group that matters.

Put $g_{iq}=\E_*X_{iq}$. Then
\begin{equation}\label{eq:loss}
 e_i-e_{i-1}\le C\sum_{q\in\cD}g_{iq}+C^2\tau/m_* .
\end{equation}
Indeed, a loss of at least $C\tau$ belongs to one of the intervals
$[q,2q)$ and is counted in full. A smaller loss on a group of mass
at most $1/C$ is at most $C$ times the mass selected at scale
$\tau$. There are at most $C$ remaining groups per class, each
with a smaller loss than $C\tau$ if it was not already counted.
Averaging over classes and dividing by $m_*$ gives \eqref{eq:loss}.

Now sum over the ordinary positions $i$ of \emph{one} block and over
$q\in\cD$. Each ordered pair of valid classes has a unique ordered
pair of predicted sites, so it contributes to at most one of the
$Lr$ bad weights. The regions are reused in later blocks, so this
bound is applied separately in each block. By \eqref{eq:detect},
\[
 10^{-2}\alpha\sum_{i,q}g_{iq}^2
       \le\delta/m_*^2+2Lr\xi .
\]
The square here uses the common partition: the two selected masses
are identical. By Cauchy--Schwarz and \eqref{eq:loss}, the increase
in the uncovered fraction before the reset is at most
\[
 C\sqrt{\frac{100Lr}{\alpha}
              \left(\delta/m_*^2+2Lr\xi\right)}
       +\frac{LC^2\tau}{m_*}
   =O(Lr\sqrt\delta)+o(1).
\]
Choose $c_0$ so that this is below $0.08$ for small $\delta$.
By \eqref{eq:ends} the first block starts below $0.01$, and by
\eqref{eq:reset} every block ends below $0.01$. Hence $e_H<0.01$.
Since $r\asymp\log(1/\delta)$, the final count in
Section~\ref{sec:reset} forces height at least
\[
 \Omega(H)=\Omega\!\left(\frac{\delta^{-9/2}}{\log(1/\delta)}\right).
\]

\section{Passage to finite graphs}\label{sec:finite}

For this section use $(u,v;\eps,b)$ for either problem, taking
$u=v=b=\eps$ in the common case. Put $d=\min(u,v,\eps,b)$.

\subsection{Equitable classes of whole vertices}\label{sec:round}

Suppose we have a weighted partition with these parameters and at
most $k$ classes on each side, possibly using auxiliary coordinates.
In the common case it counts even the diagonal pairs. We will obtain
an equitable partition with the same test sizes and at most twice
the density tolerance and exceptional proportion. Put
\[
 m=\lceil 10k/d\rceil,\qquad \xi=\frac{d^3}{100m^2}.
\]
We first approximate $W$ by a step kernel $U$ with
$\|W-U\|_{\cut}\le\xi$, using at most
$K=4^{\lceil\xi^{-2}\rceil+1}$ blocks on each side and a common
partition in the symmetric case. This is the weak regularity argument
of Frieze and Kannan~\cite{FK}. Starting with trivial partitions,
if a cut witnesses error greater than $\xi$ from the current block
averages, split by its two sides. The number of blocks grows by a
factor at most four and the energy increases by more than $\xi^2$,
by \eqref{eq:energy} and Cauchy--Schwarz on the cut. For a graph,
a maximizing cut can use whole vertices by bilinearity, so all blocks
are sets of vertices. The bound still holds for fractional tests
using auxiliary coordinates by averaging them at each vertex.

For $n\ge100(K+1)m d^{-3}$, prescribe $m$ balanced class sizes.
Give each old class $A$ exactly $\lfloor m\mu(A)\rfloor$ new classes
to represent it. At most $k$ new classes are unassigned. For each
representative of $A$ reserve in each block $D$ of $U$ exactly
\[
                    \left\lfloor(n/m)\mu_A(D)\right\rfloor
\]
vertices. The reservations for one class total at most $\lfloor n/m\rfloor$,
and in any block they total at most the available number since
\[
              \sum_A\lfloor m\mu(A)\rfloor\mu_A(D)\le m\mu(D).
\]
Fill the remaining places arbitrarily. Do this once for a common
partition or separately on each side for independent partitions.

Couple a uniform point of $A$ with a uniform vertex of a representative
$A'$ so that their blocks disagree with probability at most
\[
            1-\frac{n/m-K}{n/m+1}\le d^3/100 .
\]
Indeed the reserved count in each block divided by $n/m+1$ is
common probability mass there. Use independent couplings at the
two endpoints. Given the old point, average the test on the new
vertex conditionally to obtain a fractional test on the old class.
The relative sizes are preserved exactly. For $U$, the two test
densities differ by at most $2d^3/(100uv)\le\eps/50$, since the
kernel values agree when both block couplings match. Replacing
$U$ by $W$ in this comparison costs at most
\[
                     5m^2\xi/(uv)\le\eps/20
\]
by the two cut bounds: each represented parent has mass at least
$1/m$, and each new class has mass at least $1/(2m)$. These estimates
also hold for the whole pair. Thus representatives of a good pair
are $(u,v;2\eps)$-regular. The bad count is at most
$bm^2+2km\le2bm^2$ by the bound on the number of representatives
of each parent.

On an atomless space the same argument allocates measure
$\mu_A(D)/m$ in $D$ to each representative of $A$ and fills the
unassigned classes to mass $1/m$. The block couplings are exact.
This removes the auxiliary coordinates.

Apply this construction with all four target parameters halved.
If $n$ is below the cutoff, use singletons. In either case the
number of classes meets the required minimum for every admissible
order. The cutoff costs only a bounded number
of tower levels over $\max(k,1/d)$, proving the stated upper bounds.

\subsection{Realizing the obstructions by graphs}\label{sec:binary}

Use the lower construction with the four target parameters multiplied
by ten. It excludes weighted partitions with at most
$M=\lfloor n_H^{2/3}\rfloor$ classes on each side, even with auxiliary
coordinates. All point types have rational masses, since the sites,
labels, signs and coding parts are uniform on finite sets.

Take $n\ge4M/d$ a sufficiently large common multiple of the mass
denominators. Assign vertices to the types in the indicated
proportions, and choose each edge independently with probability
given by the kernel. In the symmetric case make one choice per
unordered pair of distinct vertices and omit loops. We may arrange
cut error at most
$\xi_0=d^4/(100M^2)$ in this labelling. Indeed the diagonal costs
at most $1/n$, and by \eqref{eq:bd} the probability that any cut
deviates from its expectation by more than $\xi_0/2$ is at most
$2\cdot4^n\exp(-\xi_0^2 n^2/8)$. Only the lower bound uses this
choice of the order.

Suppose an admissible finite equitable partition with $m\le M$
exists. Every class has size $s'\ge2/d$. On each good pair ordinary
regularity implies regularity for fractional tests of relative sizes
at least $2u,2v$ with the same tolerance. Indeed, normalizing the
row weights to sum to one gives weights at most
$1/(2us')\le1/\lceil us'\rceil$. For either sign of the discrepancy
we can only increase the signed value by taking uniform weights
on the $\lceil us'\rceil$ largest coefficients of the corresponding
linear functional. Repeat for columns. The resulting ordinary sets
meet the original thresholds.

Class masses lie in $[1/(2m),2/m]$. Returning to the original kernel
changes a test density and the whole-pair density together by at most
\[
                 4m^2\xi_0\left(1+\frac1{4uv}\right)<\eps .
\]
The bad weight is at most $4b$, plus at most $2/m\le2b$ for the
diagonal in the common case. Vertex indices within a type can be
realized by an auxiliary coordinate, and averaging over each index
reduces arbitrary tests to fractional vertex tests. We would thus
obtain a weighted partition at the enlarged parameters, a contradiction.
The fixed changes in parameters preserve both orders of growth and
the regime of Theorem~\ref{thm:ind}. This completes the proofs of
Theorems~\ref{thm:main} and~\ref{thm:ind}.

\section*{Statement of AI use.}
\addcontentsline{toc}{section}{Statement of AI use}
ChatGPT 6.3 Astra developed the constructions and proofs, including
the simplifications in this version. AI also checked the mathematical
arguments and prepared the draft and the Lean formalization.
The authors are
preparing a new version with an improved presentation to replace it.

\par\medskip\noindent\textbf{Formal verification.}\enspace
Theorems~\ref{thm:main} and~\ref{thm:ind}, the estimate
\eqref{eq:comparison} and the separation between common and independent
partitions of the same adjacency matrix have been verified in Lean~4.30.0
with Mathlib~4.30.0, without additional mathematical assumptions.
The formalization follows the main arguments of Sections~2--5.
The repository describes the alternative proofs used for some
intermediate steps.

The Lean certificate is available at
{\urlstyle{same}\url{https://github.com/Yazum/regularity-tower-height}}.

\end{document}